\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb C}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\title[Frobenius--Euler moments at odd levels]{Non-holonomicity of Hankel quotients for Frobenius--Euler moments at odd levels}
\author{Sultan Zhanakhmetov}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We study Hankel quotients of binomially weighted Frobenius--Euler polynomials at a root of unity of order at least three. At each positive odd level, outside an effectively computable finite set of pairs of rational shifts and twists, the Hankel quotients admit no P-recursive completion on any infinite arithmetic progression. The exceptional set is empty at every level $2^k-1$ and at every odd level up to eleven. A local determinant calculation reduces the problem to a Christoffel modification of a Meixner functional. We prove nonvanishing of the local norm by a uniform estimate for a reciprocal formal series and a finite integer calculation. A dyadic argument treats the central determinant at levels $2^k-1$. A certificate modulo 47 covers levels 5, 9 and 11.
\end{abstract}
\maketitle
\section{Introduction and results}
Let $0<\alpha<1$ be rational and let $z$ have order $m\ge3$. Over $E=\Q(z)$ put
\[
 \F(e^{ux})=e^{\alpha u}\frac{1-z}{1-ze^u},\qquad
 T(f)=\F(f^{(s)}/s!),\qquad L(f)=T(x^s f).
\]
Thus $\mu_j=\F(x^j)$ is the Frobenius--Euler polynomial $H_j(\alpha\mid z^{-1})$, and $L(x^j)=\binom{s+j}s\mu_j$. Indeed, with the convention
\[
 \sum_{j\ge0} H_j(x\mid v)\frac{u^j}{j!}=\frac{(1-v)e^{xu}}{e^u-v},
\]
substitution of $v=z^{-1}$ gives exactly the series above. For background on Eulerian polynomials see \cite{Carlitz}. All generating series here are formal. For any functional $V$ write
\[
 D_j(V)=\det(V(x^{i+k}))_{0\le i,k<j},\quad D_0=1,\quad
 a_j(V)=-D_{j+1}(V)D_{j-1}(V)/D_j(V)^2\quad(j\ge1).
\]
Only the middle determinant must be nonzero. On a progression of positive indices a completion assigns arbitrary complex values at the missing indices. P-recursiveness means an eventual homogeneous linear recurrence with polynomial coefficients in the progression index, not all zero.

\begin{thm}\label{main}
Let $s=2d+1$, $q=s+1$, $r=d+2$. If $D_r(L)\ne0$, no completion of $a_j(L)$ on any infinite arithmetic progression is P-recursive. For each fixed $s$ the pairs $(\alpha,z)$ failing this determinant test form an effectively computable finite set. The set is empty if $s=2^k-1$ for $k\ge1$ or if $s\in\{5,9,11\}$.
\end{thm}
This covers all odd levels through eleven. The proof uses finite computations for the norm in Section~4 and the three additional levels in Section~5. A failed test makes no prediction about the quotients. The proof does not require eventual nonvanishing of their denominators.

The arithmetic ladder in \cite{Euler,B} uses a vanishing local norm in its symmetric odd case. Here the corresponding norm is nonzero. Keeping the earlier power of the prime in the Gram form produces $x\F$, where $(x\F)(f)=\F(xf)$. The zero node disappears at this order. We give details because one block of the inverse Gram matrix loses a power of the prime. The projective argument of \cite{CU} then applies on a dense open set, even with missing indices. We include its proof for this family. The Meixner formulas are classical \cite{KLS}. We derive their normalization directly. All assertions concern individual twists. Forming Hankel quotients is nonlinear. For related determinant identities involving linear combinations of moments see \cite{Kratt}.

\section{The limit functional}
\begin{lem}\label{tail}
The conclusion about completions in Theorem~\ref{main} holds for $a_j(x\F)$, even for real $0<\alpha<1$.
\end{lem}
\begin{proof}
Define polynomials $G_n$ by
\[
 \sum_{n\ge0}G_n(x)u^n=(1-u)^{x-\alpha}(1-zu)^{-1-x+\alpha}.
\]
Their leading coefficients are $(z-1)^n/n!$. Applying $\F$ to the product of two generating series with variables $u,v$ gives $(1-zuv)^{-1}$ by substitution of the formal logarithm. Hence the monic polynomials $P_n=n!G_n/(z-1)^n$ have norms $h_n=(n!)^2 z^n/(z-1)^{2n}$. Set $g_n=G_n(0)$ and $c=\alpha+(1-\alpha)z$. Logarithmic differentiation gives
\[
 (n+1)g_{n+1}=((1+z)n+c)g_n-zn g_{n-1},\qquad g_0=1,\quad g_1=c.
\]
Consecutive values cannot both vanish. For $X_n=[g_n:g_{n-1}]$ the projective map is
\[
 F_n(X)=\frac{((1+z)n+c)X-zn}{(n+1)X}.
\]
Expansion of the bordered determinant for $P_n(0)$ gives $D_n(x\F)=(-1)^nP_n(0)D_n(\F)$. Thus on the open set of finite nonzero $X_n$,
\begin{equation}\label{obs}
 a_n(x\F)=-\frac{n(n+1)z}{(z-1)^2}\frac{F_n(X_n)}{X_n}.
\end{equation}

\smallskip\noindent\textit{Exclusion of finite invariant sets.}
Work over $\C(n)$. A nonempty finite algebraic set in the projective line carried to its translate by $F_n$ splits into rational branches. Indeed, after a full permutation of irreducible components the normalized curve of each component has a self-isomorphism covering a nonzero translation of the base. The birational inverse exists since the maps are projective automorphisms over the function field. Its finite branch locus is translation invariant, hence empty in the affine line. A cover of degree $h$ branched only at infinity has total ramification at most $h-1$, whereas Riemann--Hurwitz requires at least $2h-2$. Thus $h=1$.

There are at most two branches. For the displayed matrix of $F_n$ (numerator and denominator rows), the determinant is $zn(n+1)$ and
\[
 M(0)M(-1)=\binom{c}{1}\begin{pmatrix}c-1-z&z\end{pmatrix}.
\]
Consequently $M(N)\cdots M(-N)$ has rank one. Three distinct rational branches have distinct specializations at both $-N$ and $N+1$ for large $N$. At least two avoid the kernel and have equal images, a contradiction. Specialization is legitimate by composing first at a variable starting index and clearing the homogeneous proportionality identities before evaluating.

For a fixed branch the limit at infinity is $1$ or $z$, the fixed points of $F_\infty=1+z-z/X$. Write $X=A/B$ in coprime polynomials of equal degree. With $B_+=B(n+1)$, clearing the recurrence gives $A\mid nB_+$ and $B_+\mid(n+1)A$. Hence $A/B_+$ is constant or a constant times $n/(n+1)$. In particular $X=\lambda(1+k/n+O(n^{-2}))$ with $k$ integral. Substitution gives $(\lambda-z/\lambda)k=c-\lambda$, so $k=\alpha-1$ or $-\alpha$, impossible.
For a two-cycle both limits coincide at a fixed point $\lambda$, since $F_\infty^2$ has precisely the same fixed points ($z^2\ne1$). The nonzero rational difference $H$ of the branches satisfies
\[
 H(n+1)/H(n)=-zn/((n+1)X_1(n)X_2(n)).
\]
Its limit must be one, contradicting $-z/\lambda^2\ne1$. An invariant finite set for an iterate would give one for the original map by taking the union of its successive images with the base translated accordingly.

\smallskip\noindent\textit{Density and poles.}
On every progression the Zariski closures of successive tails of $(n,X_n)$ stabilize by Noetherianity. The stabilized closure dominates the base. Removing any finite set of base fibers leaves the same generic closure. The step map carries it birationally onto itself, since both the forward and inverse maps carry tails to tails outside finitely many fibers. A proper closure would give a finite invariant generic fiber, just excluded.

In a proposed recurrence pull each term of \eqref{obs} back to the initial $X$ by the corresponding iterate. The double poles are the inverse images of zero, one per term. Two coincident poles would give a positive iterate carrying the zero section to itself, again impossible. Removing these sections and the inverse images of infinity still leaves a dense set of actual orbit points on which every required quotient is defined. Thus the recurrence is an identity in $\C(n)(X)$. At each double pole only one term contributes, forcing every coefficient to vanish.
\end{proof}
\section{The arithmetic ladder with nonzero norm}
The matrix of $D_q(T)$ is zero above its antidiagonal in the region $i+j<s$, with antidiagonal entries one. Hence $D_q(T)=(-1)^{q(q-1)/2}$. Let $Q$ be the monic degree $q$ polynomial orthogonal to lower powers for $T$ and define its local norm by $K=T(Q^2)$. This is a bilinear squared norm with no positivity assumption.

\begin{lem}\label{local}
Assume $D_r(L)\ne0$. Write $\alpha=a/b$ in lowest terms. For all sufficiently large primes $p\equiv1\bmod bm$, at every prime of $E$ over $p$, put $N=qp-d$. Then $D_N(L)\ne0$ and
\[
 p^{-(2r-1)j}\frac{D_{N+j}(L)}{D_N(L)}
 \equiv K^j D_j(x\F)\pmod p,\qquad j\ge0.
\]
The normalized left side is integral in the local ring.
\end{lem}
\begin{proof}
All congruences are in the localization at the chosen prime, with uniformizer $p$ since $p$ splits. Moments are integral by the geometric expansion in $e^u-1$ as $1-z$ is a unit. We omit the finitely many primes at which $D_r(L)$ is not a unit. Put $I=\{i-(p-1)\alpha:0\le i<p\}$ and $\eta_{i-(p-1)\alpha}=z^i$. The geometric sum, using $z^p=z$, gives
\[
 \F(f)=\sum_{\beta\in I}\eta_{\beta}\F_y(f(\beta+py)).
\]
Zero is a node, and the chain rule yields
\[
 L(f)=\sum_{\beta\ne0}\eta_\beta p^{-s}T_y((\beta+py)^s f(\beta+py))+\eta_0 L_y(f(py)).
\]
Set $J=\prod_{\beta\in I}(x-\beta)$, $W=J^q/x^d$, $m_0=r=q-d$, $m_\beta=q$ elsewhere. For a polynomial $G$ write
\[
 \Phi_\beta(G)=y^{m_\beta}(G/W)(\beta+py)
 \left(\frac{J(\beta+py)}{pyJ'(\beta)}\right)^q,\qquad \omega_\beta=\eta_\beta J'(\beta)^{2q}.
\]
After cancellation this equals $(\beta+py)^dG(\beta+py)/(p^qJ'(\beta)^q)$ off zero and $G(py)/(p^rJ'(0)^q)$ at zero. Thus $\mathcal B(G,H)=p^{1-2r}L(GH)$ is
\[
 \sum_{\beta\ne0}\omega_\beta T((\beta+py)\Phi_\beta(G)\Phi_\beta(H))
 +p\omega_0 L(\Phi_0(G)\Phi_0(H)).
\]
Here $J'(\beta)\equiv-1$ since $J\equiv x^p-x$. Use the lower basis $E_{c,a}=p^a W/(x-c)^a$, $1\le a\le m_c$, $c\in I$. Its independence follows by partial fractions and its size is $N$. Locally $\Phi_\beta(E_{c,a})$ is integral, congruent to $y^{m_\beta-a}$ if $\beta=c$ and divisible by $p^a$ otherwise. These statements follow by cancellation of the factor at $c$ before reduction.

Let $P$ be the monic degree $r$ orthogonal polynomial for $L$, integral by the unit assumption. Write $Q_0=P$, $Q_c=Q$ otherwise. For $f=x^i$, $0\le i<j$, use upper columns
\[
 G_f=Wf+\sum_{c,a} f(c)[y^{m_c-a}]Q_c\,E_{c,a}.
\]
Then $\Phi_\beta(G_f)\equiv f(\beta)Q_\beta$. In the order nonzero nodes, zero node, upper columns, the Gram matrix has block orders
\[
 \begin{pmatrix} A&O(p)&O(p)\\ O(p)&pB&O(p)\\ O(p)&O(p)&Z\end{pmatrix}.
\]
Indeed $A$ reduces to the direct sum of the reversed moment matrices of $T$ multiplied by $\eta_\beta \beta$, and $B$ reduces to the reversed moment matrix of $L$ multiplied by $\eta_0$. Both are invertible modulo $p$. Two zero-node columns at a nonzero node each contribute a factor $p$, hence do not affect $B\bmod p$. The mixed nonzero-node and upper entries vanish modulo $p$ by orthogonality. The zero-node and upper entries have a factor $p$ at zero and at least one factor $p$ elsewhere.

Eliminating $A$ changes each remaining block by $O(p^2)$. The next pivot is $p(B+O(p))$ and has inverse of order $O(p^{-1})$. Since both mixed blocks are $O(p)$, the second correction to $Z$ is $O(p)$. This proves invertibility of the lower block over $E$ and leaves, modulo $p$, the pairing
\[
 K\sum_{\beta\ne0}\eta_\beta \beta f(\beta)g(\beta)\equiv K\F(xfg).
\]
The lower basis determinant cancels in the quotient of Gram determinants. The added columns are monic of consecutive degrees starting at $N$, so the determinant of the final Schur complement is exactly the normalized quotient in the statement.
\end{proof}

\begin{cor}\label{transfer}
If $K D_r(L)\ne0$, the non-holonomicity assertion of Theorem~\ref{main} holds.
\end{cor}
\begin{proof}
For each fixed $j\ge1$ with $D_j(x\F)\ne0$, the lemma at $j-1,j,j+1$ gives $a_{N+j}(L)\equiv a_j(x\F)$ for all sufficiently large indicated primes. The powers and the scalars cancel. Fix a progression $n\equiv u\bmod H$. A recurrence on any completion yields a nontrivial relation with coefficients $P_i(n)\in E[n]$ on all sufficiently large fully defined windows $n,n+H,\ldots,n+hH$ in that class. Indeed use the complex recurrence only on these windows. Its coefficient matrix for the finitely many unknown polynomial coefficients has entries in $E$, and its row space has a finite basis, so a nonzero kernel descends to $E$.

Take primes $p\equiv1\bmod bmH$, infinitely many by Dirichlet's theorem. For fixed $j\equiv u-r\bmod H$ with all corresponding quotients of the limit functional defined, $N+j$ is in the original class. Reduce the relation and use $N+j\equiv j-d\bmod p$. We obtain
\[
 \sum_{i=0}^h P_i(j-d)a_{j+iH}(x\F)=0
\]
over $E$, since a fixed nonzero element has positive valuation at only finitely many primes. The last paragraph of Lemma~\ref{tail} excludes even a relation restricted to fully defined windows.
\end{proof}
\section{The local norm}
\begin{thm}\label{norm}
For every positive odd $s$ and every root of unity of order $m\ge3$ we have $K\ne0$. The proof includes a finite integer calculation for $q\le158$.
\end{thm}
\begin{proof}
Write $n=q$, $N=n+1$ locally and put
\[
 B(u)=\sum_{j\ge0}\binom{n-1+j}j\mu_j u^j,\qquad B^{-1}=\sum_{j\ge0}b_j u^j.
\]
Then $Q(x)=\sum_{j=0}^n b_j x^{n-j}$, since $T(x^iQ)$ extracts the convolution at $i+1$ for $0\le i<n$. At $i=n$ the omitted term gives $K=T(x^nQ)=-b_N$. Translating $\alpha$ by $h$ replaces $Q(x)$ by $Q(x-h)$ because differentiation commutes with translation. Thus $K$ is independent of $\alpha$. Set $\alpha=1/2$ and by cyclotomic conjugacy take $z=e^{2ia}$, $a=\pi/m$. Indeed the original expressions are rational in $z$ over $\Q$ without poles away from one.

Substituting $-2iau$ in the exponential generating function gives
\[
 S(u)=\frac{\sin a}{\sin(a(1-u))}=\sum c_j u^j,\quad
 F(u)=B(-2iau/n)=\sum f_j u^j,
\]
\[
 f_j=c_j P_j,\quad P_j=\prod_{k=0}^{j-1}(1+k/n).
\]
We show $[u^N]F^{-1}\ne0$. Only truncations of $F$ are estimated analytically.

\smallskip\noindent\textit{Coefficient bounds.}
For $j\ge1$ the residue theorem gives
\[
 c_j=C\sum_{k\in\Z}\frac{(-1)^k}{(1+km)^{j+1}},\qquad C=\frac{\sin a}{a}.
\]
Integrate $S(u)u^{-j-1}$ on squares centered at one with half-side $(l+1/2)m$. On vertical sides the sine denominator has modulus at least one and on horizontal sides it grows exponentially. The integral tends to zero and the residues at $1+km$ are $-C(-1)^k(1+km)^{-j-1}$. Pairing opposite indices gives alternating terms decreasing in modulus, since both the sum and the positive difference of $(x-1)^{-j-1}$ and $(x+1)^{-j-1}$ decrease for $x>1$. Thus
\[
 |c_j/C-1|\le2^{-j-1}+4^{-j-1},\qquad 0<c_j\le5/4.
\]
For the upper bound the correction is negative at odd $j$, and at even $j\ge2$ the error is at most $1/8+1/64$. Also $c_0=1$.

\smallskip\noindent\textit{Uniform truncation for even $n\ge160$.}
Put $l=n/2$, $b=71/100$, $P=\sum_{j=0}^l f_j u^j$ and use the submultiplicative norm $\|A\|_b=\sum |A_j|b^j$. For $j\le l$, the arithmetic mean bound gives $P_j\le(5/4)^j$. Consequently
\[
 \|P-S\|_b\le\frac54\left(\sum_{j=1}^{80}b^j
 \left(\prod_{k=0}^{j-1}(1+k/160)-1\right)
 +\frac{(5b/4)^{81}}{1-5b/4}\right)<0.2.
\]
For $h=22b/21$ we have $ab\le h$ and $a\cot a\le1$, so
\[
 \|S^{-1}\|_b\le\cosh h+b\frac{\sinh h}{h}<2.1.
\]
Sum through degree 14 and bound the remaining terms by $4/16!$. Inverting $1+(P-S)S^{-1}$ geometrically yields $\|P^{-1}\|_b<3.7$ and $\|P^{-2}\|_b<14$. Also $0<P(1/2)<S(1/2)+0.2\le2.2$.

Put $g_j=[u^j]P^{-2}$, $R_j=f_{N-j}/f_N$ for $0\le j\le l$ and zero thereafter. Since $2(l+1)>N$, expansion to first order in $F-P$ is exact at degree $N$:
\[
 \frac{[u^N]F^{-1}}{f_N}=\frac{[u^N]P^{-1}}{f_N}-\sum_{j\ge0}g_jR_j.
\]
For $j\le l$ write $R_j=(c_{N-j}/c_N)W_j$ with $W_j=\prod_{k=0}^{j-1}(2-k/n)^{-1}$. Pairing outer factors in the denominator gives products at least $2(2-(j-1)/n)\ge3$ and any unpaired middle factor is at least $7/4$. Thus $W_j\le3^{-j/2}$. Since $N-j\ge81$, the coefficient ratio differs from one by less than $10^{-23}$. For $1\le j\le80$, $(W_j-2^{-j})/b^j$ is largest at $n=160$ and the maximum there is below $0.00589$ by exact arithmetic. For $j\ge81$ both $R_j$ and $2^{-j}$ are bounded by $0.58^j$, with $(0.58/b)^{81}<10^{-6}$. Hence
\[
 \sup_j b^{-j}|R_j-2^{-j}|<0.006,\qquad
 \sum g_jR_j>2.2^{-2}-14\cdot0.006>0.122.
\]
The right endpoint sum for $\int_0^1\log(1+x)\,dx$ gives $P_N\ge(4/e)^n$. As $C\ge3\sqrt3/(2\pi)$, $c_N>1/1.3$. The first term on the right of the coefficient identity has modulus at most
$3.7\cdot1.3\,b^{-1}(2.719/(4b))^{160}<0.01$.
This proves strict negativity for large $n$.

\smallskip\noindent\textit{Finite certificate.}
Let $t=\cot a>0$. The exponential coefficients $p_j(t)$ of $(\cos u-t\sin u)^{-1}$ satisfy
\[
 p_0=1,\qquad p_{j+1}=t p_j+(1+t^2)p_j'.
\]
Indeed the function is $\cos(v)\sec(u+v)$ for $\tan v=t$. Removing the positive scale $a/n$ from $F$ gives coefficients $A_j=\binom{n+j-1}j p_j$. Set
\[
 H_j=A_j-\sum_{i=1}^{j-1} A_i H_{j-i}\quad(j\ge1).
\]
These are the positive-degree coefficients of $1-(\sum A_j u^j)^{-1}$. Each has degree at most $j$ and parity $j$. For even $n=2,4,\ldots,158$ the supplied program checks that every odd coefficient of $H_{n+1}$ through degree $n+1$ is positive, a total of 3239 integer comparisons. Thus $H_{n+1}(t)>0$.
\end{proof}
\section{The central determinant}
\begin{lem}\label{finite}
For each fixed odd $s$ only finitely many admissible pairs can have $D_r(L)=0$, and they can be listed by finite exact arithmetic.
\end{lem}
\begin{proof}
Put $t=z/(1-z)$. In terms of Stirling numbers $S(j,a)$ of the second kind,
\[
 m_j=\sum_{a=0}^j a!\,S(j,a)t^a,\qquad
 \mu_j=\sum_{i=0}^j\binom ji\alpha^{j-i}m_i .
\]
These follow by expanding $(1-t(e^u-1))^{-1}$. Write $h=r(r-1)$. The polynomial $D_r(L)$ in $\alpha,t$ has degree at most $h$ in each variable by the permutation expansion. Its coefficient of $\alpha^h$ is
\[
 C_s=\det\left(\binom{s+i+j}s\right)_{0\le i,j<r}\ne0.
\]
Indeed forward differences of orders $j$ on the columns starting at column zero give $\binom{s+i}{s-j}$. Divide row $i$ by $\binom{s+i}s$, remove the nonzero falling factorial $s(s-1)\cdots(s-j+1)$ from column $j$ (as $r-1\le s$), and multiply row $i$ by $(i+1)\cdots(i+r-1)$. The remaining columns evaluate monic polynomials $(i+j+1)\cdots(i+r-1)$ of distinct degrees $r-1-j$ at distinct integers.

At $z=0$ the determinant is $C_s\alpha^h\ne0$. Thus for fixed rational $\alpha$ the polynomial $(1-z)^h D_r(L)$ in $z$ is nonzero of degree at most $h$. A primitive root of order $m$ can be a zero only if $\varphi(m)\le h$, hence $m\le2h^2$ by multiplying the prime-power bounds for $\varphi(m)^2/m$ (only the factor at $2$ can be below one). For each remaining order take one primitive root and compute the field norm of $D_r(L)$ as a polynomial in $\alpha$. Its leading coefficient is $C_s^{\varphi(m)}$. Clearing denominators and applying the rational root test gives the finite list, with conjugacy taking care of all primitive roots.
\end{proof}

\begin{lem}
If $s=2^k-1$ with $k\ge1$, then $D_r(L)\ne0$ for every admissible pair.
\end{lem}
\begin{proof}
Let $R=2^{k-1}$, so $r=R+1$, and normalize a valuation above two by $v(2)=1$. Write $\epsilon=v(1-z)=-v(t)$. If $m$ has an odd factor greater than one, $\epsilon=0$ since a nontrivial odd-order root cannot reduce to one by the geometric sum. For $m$ a power of two the product of $1-z^a$ over primitive exponents is two and their ratios to $1-z$ are units. Hence $0\le\epsilon\le1/2$.

If $v(\alpha)<0$, replace $\mu_j$ by $\alpha^{-j}\mu_j$ by scaling rows and columns. All scaled moments are units since $v(m_i)\ge-i/2$ and $v(\alpha)\le-1$. In this case set $\epsilon=0$ for the following minimum argument.

Suppose now $v(\alpha)\ge0$. If $\epsilon=0$, then $m_i\equiv t$ in the residue field for every $i\ge1$. As $\bar\alpha\in\{0,1\}$, the binomial sum gives $\bar\mu_j=\bar t+\bar\alpha$ for $j\ge1$, nonzero since $1+t=1/(1-z)$ is a unit. For $\epsilon>0$, $v(a!)\ge\lfloor a/2\rfloor$ gives $v(m_i)\ge-\epsilon$. At $i$ a power of two the $a=1$ summand alone attains this bound. For $a\ge4$ use $v(a!)>(a-1)/2$ (count multiples of four as well). The possible tie at $a=3$, $\epsilon=1/2$ disappears since $ S(i,3)$ is even for even $i$ by the Stirling recurrence and $ S(j,2)=2^{j-1}-1$ for $j\ge2$. For $i=1$ this term is absent. Internal binomial coefficients at a power of two are even. Thus $v(\mu_R)=v(\mu_{2R})=-\epsilon$, and $v(\mu_j)\ge-\epsilon$ for $j\ge1$.

Finally for $1\le j\le2R$,
\[
 v\binom{s+j}s=k-v(j)
\]
by cancelling $v(2^k+i)=v(i)$ for $0<i<2^k$. Row zero has its unique minimum at column zero, row $R$ at column $R$, and each interior row $i$ at column $R-i$ since $R$ alone has valuation $k-1$ among $1,\ldots,2R-1$. The minima occupy distinct columns. Exactly one determinant term has minimum valuation, proving nonvanishing.
\end{proof}

\begin{lem}\label{small}
For $s=5,9,11$ the central determinant is nonzero for every rational $0<\alpha<1$ and every twist of order $m\ge3$.
\end{lem}
\begin{proof}
Use $t=z/(1-z)$ and let $P_s(A,t)$ be the determinant in Lemma~\ref{finite} with $\alpha$ replaced by $A$. It belongs to $\Z[A,t]$, has degree at most $h$ in each variable and leading coefficient $C_s$ in $A$. The following table gives the exact certificate. The fourth column counts orders $m\ge3$ with $\varphi(m)\le h$. The last column counts pairs $(m,a)$ passing the divisibility test below.
\[
\begin{array}{c|r|r|r|r}
 s&h&C_s\bmod47&\#m&\#(m,a)\\ \hline
 5&12&20&24&0\\
 9&30&43&55&0\\
 11&42&6&83&0
\end{array}
\]
Suppose $P_s(\alpha,t)=0$ for a primitive $m$th root $z$. By Lemma~\ref{finite}, $\varphi(m)\le h\le42$, so $47\nmid m$ and $1-z$ is a unit at every prime over 47. Hence $t$ is integral there. Since $C_s$ is a unit, a negative valuation of $\alpha$ would give the leading term in $A$ a unique minimum valuation. Thus $\alpha$ reduces to some $a\in\mathbb F_{47}$.

Write $e=\varphi(m)$ and define
\[
 B_m(T)=(1+T)^e\Phi_m\!\left(\frac{T}{1+T}\right),
\]
where $\Phi_m$ is the cyclotomic polynomial. This polynomial has degree $e$ and is a scalar multiple of the minimal polynomial of $t$ since the substitution is invertible. Its leading coefficient $\Phi_m(1)$ is a unit at 47, as $X^m-1$ is separable modulo 47. Therefore polynomial division over $\Z_{(47)}$ and reduction give the necessary condition
\[
 B_m(T)\mid P_s(a,T)\quad\text{in }\mathbb F_{47}[T].
\]
It is essential here to reduce the full divisibility relation over the rationals. Testing for a single common root would be weaker.

The program \texttt{anc/central.py} enumerates $3\le m\le 2h^2$ by the totient sieve and constructs $\Phi_m$ by the M\"obius product. For each of the 47 residues $a$, it computes the determinant at $T=0,\ldots,h$ using the moment recursion
\[
 \mu_0=1,\qquad \mu_j=a^j+T\sum_{i=0}^{j-1}\binom ji\mu_i.
\]
These $h+1$ distinct samples recover $P_s(a,T)$ by Newton interpolation. Division by each monic normalization of $B_m$ gives a nonzero remainder in all $47(24+55+83)=7614$ cases. This excludes every possible pair.
\end{proof}
Together with Theorem~\ref{norm} and Corollary~\ref{transfer}, these lemmas prove Theorem~\ref{main}.

\section*{Scope and reproducibility}
The finite sets in Lemma~\ref{finite} are potential failures of the local argument. We leave their emptiness at general odd levels open. The case $z=-1$ is excluded both by the projective two-cycle test and by the local norm calculation. The independent check in \texttt{anc/direct.py} constructs the determinant directly in $z$ by subset expansion and divides by $\Phi_m$ without interpolation. The file \texttt{anc/check.py} uses standard Python 3.8 or later with assertions enabled. It performs the integer sign test and checks the rational estimates for truncation and coefficient ratios. No floating-point comparisons enter the certificate.

As a separate check, \texttt{anc/ladder.py} evaluates the determinant congruence directly at $\alpha=1/2$ for a primitive cube root, $p=7,13,19$, $s=1,3,5$ and $j=1,2,3$. The pair $(p,s)=(7,5)$ is excluded because both $K$ and $D_r(L)$ reduce to zero there. All 24 remaining comparisons pass. For $\alpha=1/3$, $m=4$ and $p=13$, the same ranges of $s$ and $j$ give nine further successful comparisons. These examples are independent of the sign certificate and are not used to prove the theorem.
\section*{Disclosure}
ChatGPT assisted with the mathematical arguments, computational checks and writing. This manuscript has not undergone independent external peer review.

\end{document}